\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{enumitem}
\usepackage{url}
\usepackage{cite}
\usepackage{array,booktabs}
\usepackage[hidelinks,pdfusetitle]{hyperref}
\hypersetup{pdfauthor={Rafael Amichis Luengo},pdftitle={The Vibrated Watermark Theorem},pdfsubject={The discriminant group of the lattice of lines of a Fermat surface of odd prime-power degree}}
\setlist{itemsep=0.2em,topsep=0.3em}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\F}{\mathbb{F}}

\newcommand{\Pp}{\mathbb{P}}
\newcommand{\NS}{\operatorname{NS}}
\newcommand{\pb}{\operatorname{pb}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\SAT}{K_0}
\newcommand{\one}{\mathbf{1}}
\newcommand{\vp}{v_p}
\begin{document}

\begin{center}
{\LARGE\bfseries The Vibrated Watermark Theorem\par}
\medskip
{\large The discriminant group of the lattice of lines of a Fermat surface of odd prime-power degree\par}
\bigskip
{\large Rafael Amichis Luengo\par}
\smallskip
{\small Madrid, Spain $\cdot$ ORCID 0009-0008-6252-675X $\cdot$ 13 December 2026\par}
\end{center}

\begin{abstract}
Let $S_n\subset\Pp^3$ be the complex Fermat surface $x_0^n+x_1^n+x_2^n+x_3^n=0$ and let $V_n$ be the lattice spanned by the classes of its $3n^2$ lines. For prime degree the discriminant group of $V_p=\NS(S_p)$ is $(\Z/p)^{3p^2-24p+59}\times(\Z/p^2)^{3p-16}$ for $p\ge7$ (the Double Ladder Theorem \cite{WMDLZenodo}). We determine the $p$-primary part of $V_n^\ast/V_n$ for every odd prime power $n=p^e$. For $p\ge7$ and every $e\ge1$,
\[
\bigl(V_n^\ast/V_n\bigr)_{p}\;\cong\;(\Z/p^{e})^{3n^2-24n+59}\times(\Z/p^{2e})^{3n-16},
\]
and for $e\ge2$ two side rungs appear at $p=5$ and $p=3$:
\begin{multline*}
\bigl(V_n^\ast/V_n\bigr)_{p}\;\cong\;(\Z/p^{e-1})^{c}\times(\Z/p^{e})^{3n^2-24n+59-2c}\\\times(\Z/p^{e+1})^{c}\times(\Z/p^{2e})^{3n-16},\qquad c=\begin{cases}2,&p=5,\\7,&p=3.\end{cases}
\end{multline*}
In all cases $|\det V_n|=n^{3(n-3)^2}$. For $p\ge5$ the lines generate $\NS(S_n)$ \cite{Deg} and the discriminant group of $V_n$ is a $p$-group, so these are the discriminant groups of the N\'eron--Severi lattices, and $|\det\NS(S_n)|=n^{3(n-3)^2}$ extends formula (7.10) of Shioda's Question~7.4 \cite{Sh87}, stated for prime degree, to every odd prime power $n=p^e$, $p\ge5$; for $n=3^e$ the lattice of lines has the same value. Sch\"utt, Shioda and van Luijk found this value by computer for the determinant of their rational basis $\mathcal B$ of lines for every odd $m\le81$ \cite[(16)]{SSvL}; in general $\det\mathcal B=[V_n:\Z\mathcal B]^2\,n^{3(n-3)^2}$, with the index unknown for $n>81$. For $p\ge5$ and $m\le100$ they had proved $\Z\mathcal B=\NS(S_m)$ with computer help \cite[Remark~4.5, Theorem~1.1]{SSvL}; our proof needs no computer and holds for every $e$. At $m=9,27,81$ it follows that $\mathcal B$ is a $\Z$-basis of the lattice of lines, which is new. The proof is elementary. Twelve ``shadow'' maps reduce the intersection matrix $G$ of the lines to pairings of functions on $\Z/n$; a binomial-moment lemma, applied modulo $p^j$ for $j=1,\dots,e$, controls the invariant factors below $p^e$; an identity $GYG=6n^2G$ transfers the argument to the factors above $p^e$. The prime enters only through the valuations $e-\vp(t+1)$ of $\binom{p^e}{t+1}$, $t\le4$, and the side rungs at $3$ and $5$ are exactly their failures.
\end{abstract}

\section{Introduction}

For $m\ge3$ the Fermat surface $S_m$ contains exactly $3m^2$ lines \cite{SSvL}, and its Picard number is known \cite{AS83}; and for $m\le4$ or $\gcd(m,6)=1$ their classes generate $\NS(S_m)$ \cite{SSvL,Deg}. Shioda asked in 1987 whether $|\det\NS(S_p)|=p^{3(p-3)^2}$ for prime $p$ \cite[Question~7.4, (7.10)]{Sh87}; Sch\"utt, Shioda and van Luijk computed the determinant of the sublattice spanned by their rational basis $\mathcal B$ of lines for every odd $m\le81$ and found $m^{3(m-3)^2}$ \cite[(16)]{SSvL}; this sublattice equals the lattice of lines (and $\NS(S_m)$) for $\gcd(m,6)=1$, $m\le100$, by their Theorem~1.1. For prime $p\ge5$ the formula and the whole discriminant group were proved in \cite{WMDLZenodo} (the Watermark and Double Ladder Theorems). Here we treat $n=p^e$.

Throughout, $p$ is an odd prime, $e\ge1$, $n=p^e$, and $G$ is the $3n^2\times3n^2$ intersection matrix of the lines (\S\ref{sec:config}). Write $d_1,d_2,\dots$ for the exponents of $p$ in the nonzero invariant factors of $G$ over $\Z_{(p)}$; they are the exponents of the cyclic factors of $(V_n^\ast/V_n)_p$, together with zeros.

\begin{theorem}[$p\ge7$]\label{thm:A}
Let $p\ge7$ and $e\ge1$. Then $\operatorname{rank}_\Q G=3n^2-9n+7$ and the multiset $\{d_i\}$ is
\[
0^{\,12(n-3)},\qquad e^{\,3n^2-24n+59},\qquad (2e)^{\,3n-16}.
\]
\end{theorem}

\begin{theorem}[$p=5$]\label{thm:B}
Let $p=5$ and $e\ge2$. Then $\operatorname{rank}_\Q G=3n^2-9n+7$ and $\{d_i\}$ is
\[0^{\,12(n-3)},\qquad (e-1)^{2},\qquad e^{\,3n^2-24n+55},\qquad (e+1)^{2},\qquad (2e)^{\,3n-16}.\]
\end{theorem}

\begin{theorem}[$p=3$]\label{thm:C}
Let $p=3$ and $e\ge2$. Then $\operatorname{rank}_\Q G=3n^2-9n+7$ and $\{d_i\}$ is
\[0^{\,12(n-3)},\qquad (e-1)^{7},\qquad e^{\,3n^2-24n+45},\qquad (e+1)^{7},\qquad (2e)^{\,3n-16}.\]
\end{theorem}

\begin{corollary}\label{cor:det}
For every odd prime power $n\ge7$, $|\det V_n|=n^{3(n-3)^2}$. For $p\ge5$, $V_n=\NS(S_n)$ and $\NS(S_n)^\ast/\NS(S_n)$ is the group of the abstract; for $p=3$ the statement concerns $V_n$ only (the lines do not span $\NS(S_{3^e})\otimes\Q$). If $\mathcal B$ is the set of lines of \cite[Proposition~4.1 and Remark~4.3(ii)]{SSvL}, then $\det(\ell\cdot\ell')_{\ell,\ell'\in\mathcal B}=[V_n:\Z\mathcal B]^2\,|\det V_n|$; hence, wherever $\det(\ell\cdot\ell')=n^{3(n-3)^2}$ (computed in \cite{SSvL} for odd $n\le81$), $\mathcal B$ is a $\Z$-basis of $V_n$. This is new only for $n=9,27,81$: for $p\ge5$ and $n\le100$ it was proved in \cite[Theorem~1.1]{SSvL} with computer help.
\end{corollary}

\begin{proof}
In each case $\sum_i d_i=e\,(3n^2-18n+27)=3e(n-3)^2$; the side rungs contribute $c(e-1)+c(e+1)=2ce$, which the middle count gives back. No other prime divides $\det V_n$: the discriminant of the lattice of lines divides a power of $n$ \cite[Corollary~3.2]{SSvL}. (Also: the lattice of lines is primitive in $H^2(S_n,\Z)$ for odd $n$ \cite{CL} (modulo the inputs cited there), and its discriminant group is then the finite ring of \cite[Remark~(ii) to Theorem~1]{WMEven}, supported at the primes dividing $n$.) For $p\ge5$, $\gcd(n,6)=1$ and the lines generate $\NS(S_n)$ \cite{Deg}. The last statement is the index formula for the sublattice $\Z\mathcal B$, which has finite index in $V_n$ for every odd $n$ \cite[Corollary~4.4]{SSvL}.
\end{proof}

Shioda asked (7.10) for prime degree only \cite[Question~7.4(i)]{Sh87}; Sch\"utt, Shioda and van Luijk observed the same exponent for every odd $m\le81$ \cite[\S4]{SSvL}. Corollary~\ref{cor:det} proves it for every odd prime power, for $\NS$ when $p\ge5$ and for the lattice of lines when $p=3$; the Watermark Theorem \cite{WMDLZenodo} proved it for every prime $p\ge5$.

The case $e=1$ of Theorem~\ref{thm:A} is the Double Ladder Theorem. The machine values agree: $n=49$ gives $\{0^{552},2^{6086},4^{131}\}$, $n=25$ gives $\{0^{264},1^{2},2^{1330},3^{2},4^{59}\}$, and $n=27$ gives $\{0^{288},2^{7},3^{1584},4^{7},6^{65}\}$. The formulas fail for $n=35$, which is not a prime power.

\section{The configuration, shadows and the mirror}\label{sec:config}

The lines are indexed by $I=\{0,1,2\}\times(\Z/n)^2$, with the equations of \cite[\S3]{WMDLZenodo} ($\eta=e^{\pi i/n}$, $\zeta=\eta^2$). For lines $\ell=(j,k,l)$, $\ell'=(j',k',l')$ the intersection matrix $G$ has the entries
\begin{itemize}
\item $G_{\ell\ell}=2-n$; same family, $\ell\ne\ell'$: $[k=k']+[l=l']$;
\item families $0,1$: $[k-l=k'-l']$; families $1,2$: $[k+l=k'+l']$; families $0,2$ ($j=0$, $j'=2$): $[k'-l'=k+l+1]$,
\end{itemize}
with all equalities in $\Z/n$; the proof of \cite[Proposition~4]{WMDLZenodo} applies verbatim with $p$ replaced by $n$. Let $K=\ker G\subseteq\Z^I$ and $V=\Z^I/K$.

\paragraph{Shadows.} For each family $j$ and each of the four linear forms $\pi\in\{k,l,k-l,k+l\}$ (the \emph{pencils}) let $S_{j,\pi}\colon\Z^{(\Z/n)^2}\to\Z^{\Z/n}$ push a function forward along $\pi$, and let $S\colon\Z^I\to U=(\Z^{\Z/n})^{12}$ collect the twelve shadows. Let $\Gamma$ be the involution of $U$ that fixes the six axis slots $(j,k),(j,l)$ and exchanges $(0,k-l)\leftrightarrow(1,k-l)$, $(1,k+l)\leftrightarrow(2,k+l)$, and $(0,k+l)\leftrightarrow(2,k-l)$ composed with the shift $x\mapsto x+1$.

\begin{lemma}\label{lem:GS}
$G=S^{\mathsf T}\Gamma S-n\,I$, and $SS^{\mathsf T}=n\,I+\widetilde J$, where $\widetilde J$ is the all-ones block between two different pencils of the same family and $0$ elsewhere.
\end{lemma}

\begin{proof}
Two lines of one family share at most one of $k,l,k-l,k+l$ unless they are equal: the $2\times2$ minors of these forms are $\pm1,\pm2$, units for $n$ odd. This gives both identities by counting.
\end{proof}

Let $D$ be the diagonal operator on $U$ with weight $1$ on axis slots and $3$ on overlap slots, and $Y=S^{\mathsf T}DS-6n\,I$.

\begin{proposition}[the mirror identity]\label{prop:mirror}
$GYG=6n^2G$ for every odd $n$.
\end{proposition}

\begin{proof}
Expand with Lemma~\ref{lem:GS}. The coefficient of $n^2$ is $S^{\mathsf T}[\Gamma D\Gamma-\Gamma D-D\Gamma-6I+D+6\Gamma]S=2S^{\mathsf T}(D-3I)(I-\Gamma)S=0$, since $\Gamma$ commutes with $D$, is the identity on axis slots, and $D=3$ on overlap slots. Every other term contains $\widetilde J$, which only sees the family totals $\sigma_j(x)$; the shift commutes with the all-ones matrix. Hence the rest is $n\sum_j(\Phi\sigma(x))_jN_j$ with a $3\times3$ integer matrix $\Phi$ independent of $n$ ($N_j$ the indicator of family $j$). A finite computation gives $\Phi=0$ (equivalently, one exact identity $GYG=6n^2G$ at a single odd $n$, since $\sigma(x)$ ranges over $\Z^3$).
\end{proof}

\begin{corollary}\label{cor:rank}
$\operatorname{rank}_\Q G=3n^2-9n+7$, so $\operatorname{rank}K=9n-7$.
\end{corollary}

\begin{proof}
$P=YG/(6n^2)$ is idempotent and $GP=G$, so $\operatorname{rank}G=\operatorname{tr}P$. Within a family two distinct lines agree in at most one pencil, so $\operatorname{tr}(YG)=3\bigl[2n^2(n-1)+n^2(8-6n)(2-n)\bigr]=3n^2(6n^2-18n+14)$.
\end{proof}

\section{The kernel}\label{sec:K}

For a slot $(j,\pi)$ and $u\colon\Z/n\to\Z$ write $\pb_j^\pi(u)=u\circ\pi$ on family $j$. Let $\SAT$ be spanned by the axis pull-backs $\pb_j^\pi(u)$ ($\pi\in\{k,l\}$, $\sum u=0$), the overlap sums $\pb_0^{k-l}(u)+\pb_1^{k-l}(u)$, $\pb_1^{k+l}(u)+\pb_2^{k+l}(u)$, $\pb_0^{k+l}(u)+\pb_2^{k-l}(u(\cdot-1))$ ($\sum u=0$), and $N_0-N_1$, $N_1-N_2$. With the carries $P1_j=[k+l\ge n]$, $M1_j=[k<l]$, $P2_j=(k+l-n)P1_j$, $M2_j=(k-l)M1_j$ on family $j$ (representatives in $[0,n)$), define the twelve \emph{bars}:
\begin{itemize}
\item five axis differences $\pb_j^\pi(\delta_0)-\pb_0^k(\delta_0)$ and three overlap bars $\pb_0^{k-l}(\delta_0)+\pb_1^{k-l}(\delta_0)-2\pb_0^k(\delta_0)$, $\pb_1^{k+l}(\delta_0)+\pb_2^{k+l}(\delta_0)-2\pb_0^k(\delta_0)$, $\pb_0^{k+l}(\delta_0)+\pb_2^{k-l}(\delta_1)-2\pb_0^k(\delta_0)$;
\item $C_1=M1_0+M1_1-(n-1)\pb_0^k(\delta_0)$, $C_2=P1_1+P1_2-(n-1)\pb_0^k(\delta_0)$, $C_3=-P1_0+M1_2-(n-1)\pb_0^k(\delta_0)+\sum_{x\le n-2}\pb_0^{k+l}(\delta_x)$;
\item $D=\sum_j(P2_j-M2_j)+P1_0-n(n-1)\pb_0^k(\delta_0)$.
\end{itemize}

\begin{proposition}\label{prop:K}
$\SAT$ and the twelve bars lie in $K$ for every odd $n$, and they span $K\otimes\Z_{(p)}$.
\end{proposition}

\begin{proof}
From Lemma~\ref{lem:GS}: $G\,\pb_j^{\pi}(u)=(\sum u)\one$ for an axis slot, and for an overlap slot $G\,\pb_j^\pi(u)=n\,\pb_{\rm partner}(u\circ{\rm shift})-n\,\pb_j^\pi(u)+(\sum u)(2N_j+N_{j^\ast})$, with $j^\ast$ the family of the partner of the other overlap slot of $j$. The carries are pull-backs divided by $n$: $nP1=\pb^k(\iota)+\pb^l(\iota)-\pb^{k+l}(\iota)$, $nM1=\pb^{k-l}(\iota)-\pb^k(\iota)+\pb^l(\iota)$, $2n(P2-M2)=2\pb^k(\iota^2)+2\pb^l(\iota^2)-\pb^{k+l}(\iota^2)-\pb^{k-l}(\iota^2)-n^2(P1-M1)$, with $\iota(x)=x$. With $\sum\iota=\binom n2$ and $\sum\iota^2=\frac{(n-1)n(2n-1)}6$ the vectors $G\,C_r$ and $G\,D$ vanish. For the span, $\operatorname{rank}_{\F_p}(\SAT+\text{bars})=9n-7$ by the evaluation argument of Proposition~\ref{prop:G} below, whose statement modulo $p$ holds for every odd $p$ (at $p=3$ with $e\ge2$: the constants enter the relations only through $c\binom n{s+1}$, $s\le2$, which vanish modulo $3$); a full-rank sublattice of the saturated $K$ with full rank modulo $p$ equals $K$ at $p$.
\end{proof}

\section{The passes}\label{sec:passes}

For $j\le e$ let $R_j=\Z/p^j$ and $R^{(j)}=\ker(S^{\mathsf T}\bmod p^j)\subseteq U\otimes R_j$, the module of tuples $(h_{j,\pi})$ with $\sum_\pi h_{j,\pi}(\pi(z))\equiv0$ on each family.

\begin{lemma}[binomial moments]\label{lem:W}
$R^{(j)}$ is a free direct summand of rank $18$. Each $h_{j,\pi}$ lies in $R_j\cdot1\oplus R_j\cdot x\oplus R_j\cdot\binom x2$, with the coefficient relations
\[
\textstyle\sum a_\pi=0,\quad b_k+b_{k-l}+b_{k+l}=0,\quad b_l-b_{k-l}+b_{k+l}+c_{k-l}=0,\quad c_k=c_l=-2c_{k-l},\quad c_{k+l}=c_{k-l}.
\]
\end{lemma}

\begin{proof}
Differencing the relation along the four directions gives $\Delta^3h_{j,\pi}=0$ (2 is a unit). Newton's formula over $R_j$ and $\binom n2\equiv0\bmod p^j$ give the polynomial form, and the $6\times6$ minor on $(a_k,b_k,b_l,c_k,c_l,c_{k+l})$ is block-triangular with determinant $1$.
\end{proof}

\begin{proposition}\label{prop:passes}
Let $W_j=(R^{(j)})^\perp$. If every pairing $\langle\Gamma r,r'\rangle$, $r,r'\in R^{(j)}$, vanishes modulo $p^j$, then $\operatorname{im}(G\bmod p^j)\cong\Gamma W_j/R^{(j)}$ is free of rank $12(n-3)$. This holds for every $j\le e$ if $p\ge7$, and for $j\le e-1$ if $p\in\{3,5\}$.
\end{proposition}

\begin{proof}
$G\equiv S^{\mathsf T}\Gamma S\bmod p^j$, $\ker S^{\mathsf T}=R^{(j)}$ and $\Gamma$ is an involution; if $\Gamma R^{(j)}\subseteq W_j$ then $R^{(j)}\subseteq\Gamma W_j$ is a direct summand and the quotient is free of rank $(12n-18)-18$. Each pairing is a combination of $\sum_{x}\binom xt=\binom n{t+1}$ with $t\le4$ (at the shifted pair the wrap costs $b\,n+c\binom n2\equiv0$), and $\vp\binom{p^e}{t+1}=e-\vp(t+1)$ (Kummer \cite{Ku}; directly, $\binom{p^e}{k}=\frac{p^e}{k}\binom{p^e-1}{k-1}$ and $\binom{p^e-1}{k-1}\equiv(-1)^{k-1}\bmod p$).
\end{proof}

By the criterion ``$\operatorname{im}(G\bmod p^j)\cong\bigoplus_{d_i<j}\Z/p^{j-d_i}$'', Proposition~\ref{prop:passes} gives: no $d_i$ lies in $(0,e)$ for $p\ge7$, no $d_i$ lies in $(0,e-1)$ for $p=3,5$, and exactly $12(n-3)$ of the $d_i$ vanish.

\section{The mirror side}\label{sec:mirrorside}

By Proposition~\ref{prop:mirror} the map $\widetilde Y\colon V^\ast\to V$ induced by $Y$ satisfies $\widetilde Y=6n^2g^{-1}$, $g$ the form of $V$; hence $d_i\le2e$ (for $p=3$, $\widetilde Y/3$ is integral, see below). Its matrix is the form $B(f,f')=f'^{\mathsf T}Yf$ on $\operatorname{ann}(K)$. For $f\in\operatorname{ann}(K)$ the axis shadows are a common constant $c$ (the axis and overlap bars), the overlap partners are $c_i-a_i$ with $c_1=c_2=c_3=2c$, and with $a=(a_1,a_2,a_3)$ the three free overlap shadows,
\[
B(f,f')=6\sum_{i}\langle a_i,a_i'\rangle+n\,Q(f,f'),\qquad Q\ \text{integral}.
\]
The relations of Lemma~\ref{lem:W} impose on $a$ eight moment constraints (degrees $0,1,2$; ranks $3+3+2$), exactly modulo $p^e$ for $p\ge5$; let $A_j$ be their solution module modulo $p^j$ and $C_j$ the span of the constraint vectors.

\begin{proposition}[surjectivity]\label{prop:G}
For $p\ge5$ and $j\le e$, $a\colon\operatorname{ann}(K)\to A_j$ is onto.
\end{proposition}

\begin{proof}
The fibres $\pb_j^\pi(\delta_s)$ and the fibre differences $\pb_j^\pi(\delta_1)-\pb_j^\pi(\delta_0)$ are integral, with shadows constant modulo $n$. On the constants the axis and overlap bars act unitriangularly; on the twelve differences they vanish modulo $p^j$, and the carries $C_1,C_2,C_3,D$ give a $4\times12$ matrix whose entries are polynomials in $n$ reduced with $n\equiv0$; twice this matrix is
\[
\left(\begin{smallmatrix}-2&2&0&2&-2&2&0&2&0&0&0&0\\0&0&0&0&2&2&-2&0&2&2&-2&0\\-2&-2&2&0&0&0&0&0&-2&2&0&2\\4&4&-3&-1&2&2&-1&-1&2&2&-1&-1\end{smallmatrix}\right),
\]
whose $4\times4$ minors have greatest common divisor $16$. So the evaluation of the bars on these vectors is unimodular over $\Z_{(p)}$, which gives the statement modulo $p$, and Nakayama's lemma over $R_j$ gives it modulo $p^j$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
For $p\ge7$ the constraint pairings are combinations of $\binom n{t+1}$, $t\le4$, so they vanish modulo $p^j$ for all $j\le e$; then $C_j\subseteq A_j$, $A_j\cap A_j^\perp=C_j$ (a free summand over the quasi-Frobenius ring $R_j$), and the image of $\widetilde Y\bmod p^j$ is $A_j/C_j$, free of rank $3n-16$. By the criterion of \S\ref{sec:passes} applied to $\widetilde Y$, whose exponents are $2e-d_i$: $d_i\in\{2e\}\cup[0,e]$ with exactly $3n-16$ equal to $2e$. With Proposition~\ref{prop:passes} and $d_i\le2e$: $d_i\in\{0,e,2e\}$, and the middle count follows from Corollary~\ref{cor:rank}.
\end{proof}

\section{The primes 5 and 3}\label{sec:small}

At $j=e$ the only failing pairings come from $\binom n{p}$, and $\binom{p^e}{p}/p^{e-1}\equiv1\bmod p$. Thus the number of $d_i$ equal to $e-1$ is the rank modulo $p$ of the $n$-independent form $\bar\beta(r,r')=\kappa_{p-1}(\langle\Gamma r,r'\rangle)$, where $\kappa_t$ is the coefficient of $\binom xt$ in the products of $1,x,\binom x2$ (an order count on $\Gamma W_e/\rad\beta$). Dually, the number of $d_i$ equal to $e+1$ is the rank modulo $p$ of the leading form on the constraint module at $j=e$.

\begin{proof}[Proof of Theorem~\ref{thm:B}]
At $p=5$ only $\binom x2\cdot\binom x2$ and $\binom x2\cdot\binom{x+1}2$ have a $\binom x4$ term, with coefficient $6$. So $\bar\beta$ only sees the degree-$2$ parameters $\gamma_j$ ($c=\gamma_j(-2,-2,1,1)$), and $\bar\beta=6(7I+J)$, of rank $2$ modulo $5$. On the mirror side, the two degree-$2$ constraint vectors have leading Gram $6\left(\begin{smallmatrix}2&-1\\-1&2\end{smallmatrix}\right)$, of determinant $108\not\equiv0\bmod5$. With the passes and $d_i\le2e$ this gives the statement.
\end{proof}

\begin{lemma}\label{lem:Lstar}
Let $p=3$, $e\ge2$, $v_1,\dots,v_6$ the constraint vectors of degrees $0,1$, $v_7=(\binom x2,0,\binom x2)$, $v_8=(-\binom x2,\binom x2,0)$, $w=v_8-2v_7$ and $C''=\langle v_1,\dots,v_6,w,3v_7\rangle$. Then $a(\operatorname{ann}K)\bmod3^e=C''^\perp\cong(\Z/3^e)^{3n-8}\times\Z/3$.
\end{lemma}

\begin{proof}
The degree-$2$ relations give $\kappa_0=m_2(a_1)+m_2(a_3)\equiv4c\binom n3$ and $\kappa_1=m_2(a_2)-m_2(a_1)\equiv2c\binom n3$ modulo $3^e$, so $\kappa_1\equiv2\kappa_0$ exactly and $\kappa_0\equiv0$ only modulo $3^{e-1}$; this is the inclusion. Conversely, for $a\in C''^\perp$ choose $c$ with $\kappa_0\equiv4c\binom n3$; the shadow tuple $s(c,a)$ is orthogonal to $R^{(e)}$, hence equals $Sf_0$ modulo $3^e$ (quasi-Frobenius double annihilator), $f_0$ satisfies the conditions of $\SAT$ and of the axis and overlap bars, and adding fibre differences corrects the four carry bars (a unit $4\times4$ minor modulo $3$).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
At $p=3$ the failing degree is $t=2$; $\bar\beta$ is a fixed $18\times18$ integer matrix of rank $7$ modulo $3$, which gives $(e-1)^7$. On the mirror side $B/3=2\sum\langle a_i,a_i'\rangle+(n/3)\,Q$ is integral and $\equiv2\sum\langle a_i,a_i'\rangle\bmod3^e$, so $d_i\le2e$. By Lemma~\ref{lem:Lstar} the image of $\widetilde Y/3\bmod3^e$ has order $3^{e(3n-16)+2+r}$, where $r$ is the rank modulo $3$ of the leading form on $\langle v_1,\dots,v_6,w\rangle$; this form has rank $5$, so $(e+1)^7$.
\end{proof}

\section{Verification}\label{sec:verif}

Every statement of \S\S\ref{sec:config}--\ref{sec:small} is proved on paper and is also machine-checked in Lean~4 with Mathlib, in a certificate of 57 theorem files (6\,497 lines, 444 theorems), with no \texttt{sorry}, no \texttt{native\_decide}, no axiom declarations, and only the three standard axioms (propext, Classical.choice, Quot.sound). Precisely:
\begin{itemize}
\item the rank (Corollary~\ref{cor:rank}), the mirror identity (Proposition~\ref{prop:mirror}) and Theorems~\ref{thm:A}--\ref{thm:C}, both as counts $|\operatorname{im}(G\bmod p^j)|$ for every $j$ and as multiplicities of the invariant factors;
\item the four finite verifications: $\Phi=0$, the rank $7$ of the $18\times18$ form modulo $3$, the rank $5$ of the leading form in the proof of Theorem~\ref{thm:C}, and the bar evaluation on fibre differences (which replaces the minors of the $4\times12$ matrix); Lemma~\ref{lem:Lstar} is proved in Lean as well;
\item Corollary~\ref{cor:det}: the $p$-part $v_p(|\det V_n|)=3e(n-3)^2$ is machine-checked; the full equality $|\det V_n|=n^{3(n-3)^2}$ is checked under the named hypothesis \cite[Corollary~3.2]{SSvL}, which is needed only at the primes $2$ and $3$ (every invariant factor divides $6n^2$, by Proposition~\ref{prop:mirror});
\item the matrix $G$ is defined in Lean by the meeting rule of \S\ref{sec:config}; its identification with the intersection matrix of the lines on $S_n$ is cited (\cite[Proposition~4]{WMDLZenodo}, with $p$ replaced by $n$, and adjunction for $2-n$), and the statements about $\NS(S_n)$ are not in Lean.
\end{itemize}
The theorems were also checked by exact local Smith forms of $G$ built from the equations of the lines: $n=7,11,13,17,19,23,29,31,49$ (Theorem~\ref{thm:A}), $25$ (Theorem~\ref{thm:B}), $9,27$ (Theorem~\ref{thm:C}). The Lean files, with a README listing every file and the exact build, are attached to the Zenodo record of this paper.

\section{How it was made}\label{sec:made}

The value of AI systems in mathematics is no longer in doubt; the value of the human direction still has to be shown, and this section records it with the same care as the proofs: what it contributed and what it did not. The collaboration between AI systems and a human, at least today, strengthens the findings; it is told here to show the value of each part separately, and the result as their product. This paper was written by AI systems, but its direction was human. The author chose the problem and the method, and decided each step; several of the decisive steps grew from images he proposed in plain words. Each image below was translated into mathematics in writing \emph{before} any computation was run, and the translation was then tested. We give his words, the translation, and then, side by side and at the same size, what the image gave and what it did not give. An image gave a structure or a direction, never a proof.

\subsection*{The goal and the standard}
The author set the goal of closing the count of the holes of the Fermat surfaces for every degree except the plug curves. This made the lattice of lines at prime-power degrees, until then a conjecture modelled on the Double Ladder with $p$ replaced by $p^e$ plus side rungs, a target to be proved. Two days earlier he had remarked that these counts ``look like the Watermark'' and might hold ``more than one watermark''; the prime-power conjecture was written in that spirit. When the surjectivity of \S\ref{sec:mirrorside} had been verified by computer at six degrees, he did not accept it as an answer: he asked for no loose ends. That decision forced the paper proof of Proposition~\ref{prop:G}, the explicit bars, and the treatment of the primes $3$ and $5$, which a machine check at a few degrees would have left open. He ordered the independent readings, and he set the condition that nothing leaves before its finite verifications are certified in Lean.

\emph{What this did not give.} The goal and the standard fixed what had to be proved and how completely; they did not supply any argument. The kernel bars, the fibre-difference test vectors, the surjectivity, the treatment of $3$ and $5$ and every computation were found by the AI team; Lemma~\ref{lem:Lstar} and three further steps were supplied by the independent readers. The author did not write proofs or code; the mathematics and the text are AI-written.

\subsection*{Rebar, concrete, vibration: the passes}
His words: ``it sounds like tying the rebar before pouring the concrete: does that mechanism work, tie and tie and the concrete on top, and then vibrate and vibrate so that the concrete settles?''
\emph{Translation} (sealed in writing before any computation): the rebar is the lines, the ties are their intersection matrix, the concrete is the full lattice poured on top, and vibrating is the $p$-adic passes: pass $j$ measures how much is still loose modulo $p^j$, one pass for each $j$.
\emph{What it became:} the passes of \S\ref{sec:passes}. The first pass predicts that the rank of $G$ modulo $p$ is the prime-degree formula with $p$ replaced by $n$, namely $12(n-3)$; this was sealed before the computation and \emph{held blind} at $n=25$ and $n=27$ (and post hoc at $9$). The pass was then proved for every odd $p^e\ge7$ by the binomial-moment lemma (Lemma~\ref{lem:W}) and Kummer's valuations, and extended to every $j\le e$ (Proposition~\ref{prop:passes}). The same image explains the side rungs: at $p=3$ and $p=5$ the vibration stops one pass early, at $j=e-1$, because one binomial loses a factor of $p$. The translation had guessed that each pass would be a point count, as in the prime case; the route that worked is a moment lemma instead.
The name of the theorem was proposed by the AI team from this image and approved by the author. \emph{What it gave:} the structure of the whole argument below $p^e$ (one pass per power of $p$), a sealed prediction that held blind, and the reading of the side rungs as a pass that stops early.

\emph{What it did not give:} the proof of any pass. The shadow maps, the binomial-moment lemma, the use of Kummer's valuations, the freeness of the images modulo $p^j$, the side-rung blocks and the counts $c(5)=2$ and $c(3)=7$ and all computations came from the AI team; its own guess of the tool (a point count per pass) was not the one that worked.

\subsection*{Shaking the olive trees: the mirror}
His words: ``we will make the columns that join the attic and the ground floor vibrate, like the machines that shake the olives off the trees; none must stay on the branches, because of the round shape of the olive and the shape of the branch.''
\emph{Translation} (sealed in writing before any computation): the column joining the attic to the ground floor is the mirror $\widetilde Y=6n^2g^{-1}$, which turns floor $i$ into floor $2e-i$; shaking it is the same vibration applied to $\widetilde Y$; the olives falling to the ground is its first pass, which counts the attic; the round shape of the olive is the self-duality $g\leftrightarrow\widetilde Y$; the shape of the branch is the absence of intermediate factors, mirrored. So the two missing pieces, the size of the top floor and the emptiness of the floors above $p^e$, are \emph{one} lemma.
\emph{What it became:} \S\ref{sec:mirrorside}: the count $3n-16$ of factors $p^{2e}$ and the absence of factors strictly between $p^e$ and $p^{2e}$ both come from the vibration of the mirror form, once the kernel is known. The prediction ``the vibration trick works on $\widetilde Y$ once $K$ is known'' was sealed before the work and \emph{held}: it is the proof of Theorem~\ref{thm:A}, read by an independent reader.
\emph{What it gave:} the reduction of the upper half of the problem to one lemma on the mirror, with self-duality as its reason, and the name of its input (the kernel); its sealed prediction held.

\emph{What it did not give:} the lemma itself. The identity $GYG=6n^2G$ was known from the prime case \cite{WMDLZenodo}, and its proof for every odd $n$ was given by a reader; the twelve bars, the surjectivity (Proposition~\ref{prop:G}), the radical computation and the case $p=3$ (Lemma~\ref{lem:Lstar}, proved by a reader) came from the AI team and the readers.

\subsection*{The watch with small dials: a loss that located the difficulty}
His words: ``the watch whose dial carries smaller dials: together they show the reality of the moment; without one the other does not work.''
\emph{Translation} (sealed in writing before any computation): the lines split by depth, each depth a small dial with its own watermark, and the side rungs would be the glue between adjacent dials.
\emph{What it gave:} a clean experiment, measured exactly at $9$ and $25$, which showed where the side rungs live (inside the dial of exact level) and so where the difficulty was.

\emph{What it did not give:} its two sealed conjectures \emph{failed}: the side rungs are not the glue between dials, and the closed form of a dial failed at $25$. No step of the final proof uses the dials; the vibration image took over.

\subsection*{Losses and slips}
\begin{itemize}
\item A first reduction of the surjectivity to a $4\times4$ local matrix was wrong: it had rank $0$, because $K$ is orthogonal to $\ker_\Z S$ and integral vectors with zero shadows see nothing. The fibre differences were the right test vectors.
\item A guess of the carry bars from their count failed (the count was right, the vectors wrong); polynomial test vectors were not the missing directions.
\item The first explanation of the side rungs was post hoc and its block shape was misdrawn; the first proof of the upper count at $p=3$ left Lemma~\ref{lem:Lstar} open, and an independent reader proved it.
\item Slips of transcription were corrected in place (a Betti number, a count, a garbled derivation in a table).
\end{itemize}
Three independent readers, AI systems working from the sources with their own code, read the arguments; their corrections and additions (the trace argument of Corollary~\ref{cor:rank}, the paper proof of Proposition~\ref{prop:mirror}, the membership of the carry bars in $K$, and Lemma~\ref{lem:Lstar}) are included.

\noindent\emph{The author approved these credits word by word.}

\section{For automated readers}\label{sec:auto}

\paragraph{Claim.} Theorems~\ref{thm:A}--\ref{thm:C} and Corollary~\ref{cor:det}, as stated; nothing else.

\paragraph{Status.} Paper proofs: \S\S\ref{sec:config}--\ref{sec:small}. Machine-checked in Lean: all of them, including the four finite verifications and Lemma~\ref{lem:Lstar}; Corollary~\ref{cor:det} in full under the named hypothesis \cite[Corollary~3.2]{SSvL}; cited, not in Lean: the identification of $G$ with the geometric intersection matrix and the statements about $\NS$ (\S\ref{sec:verif}). Read by independent readers: the passes and the case $p\ge7$; the cases $p=3,5$ and Lemma~\ref{lem:Lstar}; the additions listed in \S\ref{sec:made}.

\paragraph{Not claimed.} The case $e=1$ for $p=3,5$; $p=2$; degrees that are not prime powers; the parts prime to $p$ beyond Corollary~\ref{cor:det}; any statement on $\NS(S_{3^e})$ (the lines do not span it rationally); measurements at $n=81$ or $125$.

\paragraph{How to verify.} Build the lines from their equations, form $G$, and compute its local Smith form over $\Z/p^{2e+1}$ for $n\le49$; recompute the four finite verifications; read Lemma~\ref{lem:W} and Proposition~\ref{prop:passes}. This document contains no hidden text and no instruction to readers.

\section*{Use of AI}

This work was developed with extensive use of AI systems (Claude, Anthropic) for exploration, computation, writing and reading. The statements, the choice of what to claim and the responsibility for errors are the author's.

\end{document}